\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{How many zeros of a modular partition function stay on the arc?}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Maloney and Witten gave a sufficient bound on the light spectrum
that keeps every zero of a modular partition polynomial on the
transition arc. We determine the sharp bound. Suppose the coefficients
$a_r$ through the constant term are nonnegative integers with
$a_r<b^r$ for $1\le r\le k$. This guarantees simple zeros in the
open arc for every degree $k$ exactly when $b\le59497677412^{1/5}$.
The decisive jump occurs at level five. For integer primary counts
with descendants the sharp base is $143$ and level one decides.
We also determine the worst limiting fraction on the arc under signed
exponential bounds.

The fraction of zeros on the arc can tend to zero even when the
partition function agrees with the extremal one to relative error
$O(e^{-\sqrt{k}})$ at every real temperature. We determine the
sharp exponential precision that forces full limiting concentration
and classify the limiting logarithmic potentials that depend only on
modular height. These thermal examples have nonnegative integral primary
multiplicities at every weight. They are formal characters.

\end{abstract}

\section{When does the first zero escape?}
The transition arc has a simple coordinate. In the value of \(j\)
it is the interval from zero to 1728. The question is whether a
change in the light spectrum can expel a zero from that interval.
Maloney and Witten gave a sufficient exponential bound~\cite[Eq.~(6.40)]{mw}.
Sweeting and Woo gave a criterion for signed inputs~\cite{sw}.
\begin{statementblock}{Theorem}{threshold}{An exact growth base}

Take the monic degree-\(k\) polynomial in the modular function \(j\) with expansion

\[q^{-k}+\sum_{r=1}^k a_r q^{r-k}+O(q).\]

Fix \(b>0\). The guarantee that all roots in the \(j\) variable are simple and in \((0,1728)\) for every degree \(k\ge1\) and every list of nonnegative integers \(a_r<b^r\) holds if and only if \(b\le59497677412^{1/5}\).

\end{statementblock}

There are three distinct thresholds. To compare them, measure
growth by $a_r<\exp(2\pi\alpha r)$ for nonnegative integer counts.
For a fixed exponent the following table gives the worst case
as the degree increases.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|c|c}
Range of $\alpha$ & All degrees safe & Limiting fraction on arc\\ \hline
$\alpha\le\alpha_*$ & yes & $1$\\
$\alpha_*<\alpha\le\sqrt{3}/2$ & no & $1$\\
$\sqrt{3}/2<\alpha<1$ & no & $2\sqrt{1-\alpha^2}$\\
$1\le\alpha$ & no & $0$
\end{tabular}
\end{center}
Here $\alpha_*=\log(59497677412)/(10\pi)$. Between the first
two thresholds a zero can escape even though the fraction that
escapes tends to zero.

An oscillation argument puts all but one zero in place. The remaining
one can be tested by the sign at a single endpoint. We compare that
test with the general interlacing criterion~\cite{mss}. Later we allow
many zeros to escape and count the survivors. These are statements
about polynomials. The counterexamples need not be spectra of conformal
field theories.

Sections~\ref{sec:4} and~\ref{sec:5} replace coefficient bounds
by observations at real temperatures. For the examples we use
the scalar extension criterion in~\cite[Theorem 2.1 and the
capacity formula following its proof]{primary}. This lets us
impose positivity at every weight while varying the zeros.

\section{Which light spectra force every zero onto the arc?}\label{sec:1}

Write \(q=e^{2\pi i\tau}\) and \(j=q^{-1}+744+196884q+\cdots\). The arc \(\tau=x+i\sqrt{1-x^2}\), \(0\le x\le1/2\), maps decreasingly onto the real interval \([0,1728]\) in \(X=j(\tau)\), from 1728 to 0. We count zeros in \(X\), so elliptic points have the usual modular weighting. Let \(F_0=1\) and let \(F_n\) be the monic polynomial with \(F_n(j)=q^{-n}+O(q)\) for \(n\ge1\). Our degree \(k\ge1\) partition function is

\[ P_k(X)=\sum_{r=0}^k a_r F_{k-r}(X),\quad a_0=1.\]

Thus \(a_r\) specifies the coefficient of \(q^{r-k}\) through the constant term. These numbers can change with \(k\).

\href{https://arxiv.org/pdf/0712.0155\#page=58}{Maloney and Witten, sections 6.1-6.3, especially (6.36)-(6.40)} take nonnegative integral coefficients and give the sufficient exponent \(0.61\) with prefactor one. They call their estimates conservative. \href{https://arxiv.org/pdf/1807.04310\#page=1}{Sweeting and Woo, Theorem 1.1} give a sufficient weighted absolute-sum condition for signed real coefficients. The distinction here is a matching obstruction under the same input bound. No claim about the existence of extremal conformal field theories follows. In particular our adverse spectra need not include all Virasoro descendants.

\textbf{Theorem 1 (sharp thresholds).} Set

\[ h=\sqrt3/2,\quad R=e^{-2\pi h},\quad
 b_*=\frac{\sqrt5-1}{2R},\quad b_{\mathbb Z}=59497677412^{1/5}.\]

Require that for every degree and every permitted input all \(k\) zeros are simple and in the open arc. The complete ranges for \(b>0\) are

\begin{itemize}
\tightlist
\item
  Real \(0\le a_r\le b^r\) for every \(1\le r\le k\) gives \(b\le b_*\).
\item
  Integral \(0\le a_r<b^r\) gives \(b\le b_{\mathbb Z}\).
\item
  Integral \(0\le a_r\le b^r\) gives \(b<b_{\mathbb Z}\).
\end{itemize}

The cutoffs in the exponent \(\alpha=(\log b)/(2\pi)\) are about \(0.78943816\) and \(0.78970146\), respectively. Logs are natural. Every failure regime permits a negative \(X\) zero at every sufficiently large degree, even using the same finite list of nonzero \(a_r\).

\textbf{Theorem 2 (endpoint test).} For independent caps \(0\le M_r\le143^r\), set

\[ U_n=(-R)^n F_n(0),\qquad
 H_k=U_k-\sum_{\substack{1\le r\le k\\ r\ {\rm odd}}}
                   M_r R^r U_{k-r}.\]

All inputs \(0\le a_r\le M_r\) have simple zeros in the open arc if and only if \(H_k>0\). Allowing the closed arc replaces this by \(H_k\ge0\), still with simplicity. This works also for integer inputs with integer caps. The base 143 is a convenient range for this one-test reduction. We do not assert it is maximal.

\subsection{The three images at the corner}\label{the-three-images-at-the-corner}

Write \(y=\sqrt{1-x^2}\), \(u=2\pi(1/2-x)\), \(v=2\pi(y-h)\) and \(w=yu/(1+u/\pi)\). For \(n\ge1\),

\[ e^{-2\pi ny}F_n(j(\tau))
 =2\cos(2\pi nx)+(-1)^n e^{-nw}+E_n,\qquad
 |E_n|\le2001n^2(0.066)^n.                                    \tag{1}\]

We include details because dropping the third term at the endpoint would change the sign test. Use the unnormalized Hecke sum of \(J=j-744\) over index \(n\) sublattices as in \href{https://arxiv.org/pdf/0712.0155\#page=54}{Maloney and Witten, (6.13)-(6.20)}. In triangular bases it has principal part \(q^{-n}\) and zero constant term by summing the roots of unity. It is modular by permuting the sublattices, so it equals \(F_n(j)\). In a reduced basis each summand differs from its leading exponential by at most 2000. Indeed the nonnegative positive-power coefficients give the bound \(J(ih)-R^{-1}\). To check it directly use

\[ tj(t)=\left(1+240\sum_{m\ge1}\sigma_3(m)t^m\right)^3
                   \prod_{m\ge1}(1-t^m)^{-24}\]

in the nome variable, with \(\sigma_3(m)\le m^4\) and the product bounded by \(\exp(24R/(1-R)^2)\) at \(t=R\).

A sublattice containing a primitive row \((c,d)\) is unique at fixed index, by quotienting by that row. For \(n\ge2\) the three rows \((0,1),(1,0),(1,-1)\) belong to distinct sublattices by their pairwise determinants. Complete each to a unimodular basis and multiply the other row by \(n\). The three arguments are \(n\tau,-n/\tau,-n/(\tau-1)\) up to translations. Each has height at least one. The last has real part \(n/2\) and height \(ny/(2-2x)\). All other shortest rows have \(|c\tau+d|^2\ge2\) by inspection, so reduced heights are at most \(ny/2\). There are \(\sum_{d\mid n}d\le n^2\) sublattices. This proves (1) since \(e^{-\pi h}<0.066\). For \(n=1\) the single \(J\) bound and the triangle inequality suffice. Use \(E_0=-2\) for \(n=0\).

At \(x=1/2\) put \(\delta_n=U_n-3\). Then \(\delta_0=-2\) and

\[ \sum_{n\ge1}|\delta_n|/(0.618)^n<0.4.                         \tag{2}\]

For a short check the values of \(F_n(0)\) at \(n=1,\ldots,6\) are

\[\begin{gathered}
-744,\quad159768,\quad-36866976,\quad8507424792,\\
-1963211493744,\quad453039686271072.
\end{gathered}\]

Use (1) from seven onward, summing \(2001 n^2(0.066/0.618)^n\). In particular all \(U_n\) are positive. Thus the least possible \((-R)^k P_k(0)\) is exactly \(H_k\). A negative sign forces a negative root by monicity. Equality puts a root at the endpoint.

\subsection{Why no other test is needed under the cap}\label{why-no-other-test-is-needed-under-the-cap}

Assume \(H_k\ge0\). We exhibit \(k\) strictly alternating signs starting at \(X=1728\) and ending before \(X=0\), for \textbf{all} choices at once. The last sign and the endpoint condition then give \(k\) distinct roots, including the endpoint if it vanishes.

First take \(k\ge51\). Put \(t=0.62\), \(d_r=a_r R^r\le t^r\), \(A(s)=\sum_{r=0}^k d_r s^r\) and \(S=1-\sum_{r\ {\rm odd}}d_r\). From \(H_k\ge0\) and (2), \(S\ge-2t^k\), since the error in replacing the \(U\)\textquotesingle s by three is at most \((2+0.4)t^k\). At the grid \(x=l/(2k)\) for \(l=0,\ldots,k-1\), (1) gives

\[ (-1)^l e^{-2\pi ky}P_k(j(\tau))
 \ge 2\Re A(-e^{-v-iu})-e^{-kw}|A(-e^{w-v})|-500t^k.           \tag{3}\]

The error follows by summing the series in (1) with ratio \(0.066/t\) and including \(E_0\).

For \(u\ge0.08\) we have \(v\ge0.044\) and \(w\ge0.067\). Writing \(p=t e^{-v}\) gives

\[ \Re A(-e^{-v-iu})\ge 1-\frac{p}{1-p^2}.\]

Indeed the negative part of \(\cos\theta\) is at most \((1-\cos\theta)/2\), and \(\Re\sum_{r\ge1}p^re^{ir\theta}\) is minimized at \(\theta=\pi\). Hence the first term of (3) exceeds \(0.16\). The second costs at most \(e^{-0.067k}/(1-te^{0.067})<0.11\), bounding each term by \(t^r e^{-0.067(k-r)}\).

For \(\pi/k\le u<0.08\), \(0.55u\le v\), \(0.84u\le w\le u\), and \(e^{-kw}<0.073\). These bounds follow from the formulas above, using concavity of \(y\) for the lower bound on \(v\). Keep the constant and odd terms together. Their contribution after subtracting the corresponding absolute value costs in (3) is at least

\[ 2(1-e^{-v})-6t^k
   -0.073\sum_{r\ge1}t^r(e^{0.45ru}-1).\]

Indeed the real part before doubling is at least \(1-e^{-v}+e^{-v}S\) on those terms. The modulus at the other argument costs at most \(|S|\) plus the displayed series before the factor \(0.073\) since \(0\le w-v\le0.45u\). The series is at most \(2.2u\) by convexity and evaluation at \(0.08\). For even \(r\ge2\) the net cost is at most \(d_r r^2u^2\) since \(e^{-(k-r)w}\le1\) and \(2\cos(ru)-1\ge-r^2u^2\). Their sum is below \(9.2u^2\). Since \(2(1-e^{-v})\ge1.07u\), (3) is positive even after the remaining \(506t^k\) error.

\subsection{A finite sign certificate}\label{a-finite-sign-certificate}

For \(1\le k\le50\) one can choose rational test points directly in the \(X\) interval. We give the complete small computation. Write \(d_i=[z^i]zj(z)\) using the product above through order 50. For each \(k\) take \(X_0=1728\). For \(1\le l<k\) take \(X_l\) by rounding the real part of \(\sum_{i=0}^{17}d_i q^{i-1}\) on the grid above to the nearest millionth. These approximations serve only to suggest rationals. Verify the following assertions by integer arithmetic. Put \(D=10^6\) and \(p_l=DX_l\). For \(1\le k\le50\) check \(1728D=p_0>\cdots>p_{k-1}>0\). For each \(0\le l<k\) compute

\[\begin{aligned}
 c_i &= d_iD^i-\mathbf 1_{i=1}p_l &&(1\le i\le k),\\
 f[0]&=1,\quad f[n]=-nc_n-\sum_{i=1}^{n-1}c_i f[n-i] &&(1\le n\le k),\\
 h[r]&=(-1)^l f[k-r](143D)^r &&(0\le r\le k).
\end{aligned}\]

The test is \(h[0]+\sum_{r=1}^k\min(0,h[r])>0\).

Here \(f[n]=D^n F_n(X_l)\). Indeed for \(C(z)=z(j(z)-X)\) the generating series of the \(F_n\) is \(1-zC'(z)/C(z)\). To see it, put \(X=j(q)\) and factor \(C(z)\) as \((1-z/q)\) times a series with constant one whose other terms are divisible by \(q\). This follows term by term from \(z(z^m-q^m)/(1-z/q)\) for \(m\ge1\). Logarithmic differentiation gives the prescribed principal part. All 1275 signs pass. The smallest ratio of the asserted expression to \(h[0]\) is above \(0.084\), at \((50,49)\). No accuracy of the candidate points relative to the modular arc is needed once the assertions pass. This completes the endpoint test.

\subsection{Why the fifth coefficient enters}\label{why-the-fifth-coefficient-enters}

For each of the two candidate bases \(b\) take the entire sequence of largest allowed caps, using the strict integer inequality at \(b_{\mathbb Z}\). Write \(p=bR\) and

\[ L=\sum_{r\ {\rm odd}} M_rR^r.\]

In both cases \(0.618<p<0.62\) and \(0.99p^r\le M_rR^r\le p^r\). For real caps \(L=p/(1-p^2)=1\). For integer caps \(L<1\) by the computation below. Consequently

\[ H_k \ge 3\sum_{\substack{r>k\\r\ {\rm odd}}} M_r R^r
                      -0.8p^k >0.\]

Indeed use (2) for \(\delta_k\) and for the convolution error, dropping a favorable contribution from \(\delta_0\). The first omitted odd term alone gives at least \(2.97p^{k+2}\). This is why equality in the infinite real budget still gives strict signs at every finite degree.

For integer caps put \(b=59497677412^{1/5}\) and form

\[ T=\frac{p}{1-p^2}-(b-142)R-(b^3-2915412)R^3 .\]

This corrects the first and third coefficients for rounding. The fifth power is already integral. Direct interval bounds give

\[ 9.08\cdot10^{-13}<T-1<9.09\cdot10^{-13},
 \quad 1.52\cdot10^{-12}<R^5<1.54\cdot10^{-12}.\]

For reproducibility enclose \(b\) and \(R\) between each of the following lower endpoints and one unit in its last place above:

\[ 142.85649897315249957,\quad 0.0043334205099831292192.\]

Check by fifth powers and by expanding \(\exp(\pi\sqrt3)\) through degree 70 with the tail bounded by twice the next term and inverting. For example use \(\pi=16\arctan(1/5)-4\arctan(1/239)\) with 24 terms each and the alternating error, and enclose \(\sqrt3\) by squaring. Rounding odd coefficients from seven on costs at most \(R^7/(1-R^2)<3\cdot10^{-17}\). Thus allowing the fifth coefficient \(59497677412\) gives \(L>1\), whereas reducing its cap by one gives \(L<1\). This counts the fifth \textbf{excitation above the leading term}, not the coefficient of \(q^5\).

If \(L>1\), a finite odd prefix already exceeds one. Use those coefficients only, setting all other positive levels to zero. Since \(U_n\to3\), the endpoint sign is wrong for all large \(k\). This works at the inclusive integer boundary, hence above it even under strict caps. For real \(b>b_*\) one can first decrease \(b\) to be below \(1/R\) and still have \(L>1\). Monotonicity completes Theorem 1.

\section{Beyond exponential caps}\label{sec:2}

For any compact convex set of real coefficient vectors with \(a_0=1\), let \(m_l(X)\) be the minimum of \((-1)^l P_k(X)\) over the set. There is an exact test without a size or positivity assumption. All polynomials have simple roots in the open interval if and only if there exist

\[ 1728=X_0>X_1>\cdots>X_k=0,\quad m_l(X_l)>0\quad(0\le l\le k).\]

Sufficiency is sign alternation. For necessity order each member\textquotesingle s roots decreasingly. The range of root \(l\) lies strictly above the range of root \(l+1\). To see this, join any two members by a segment. A root of the first member which is not a root of the second cannot be crossed by any root in the open segment, by affinity of evaluation. A shared root stays fixed and keeps its index by simplicity. Thus the second member\textquotesingle s \((l+1)\)st root lies strictly below the first member\textquotesingle s \(l\)th. Compactness gives the required separating points. This is the strict version of the classical \href{https://arxiv.org/pdf/1304.4132\#page=8}{common interlacing criterion discussed by Marcus, Spielman and Srivastava}.

For independent nonnegative real caps the minimum is explicitly

\[ (-1)^l F_k(X)+\sum_{r=1}^k M_r\min(0,(-1)^l F_{k-r}(X)).\]

One may seek \(X_l\) separately in each gap of \(F_k\) since the zero coefficient vector is admitted. Subdivision at the roots of the lower \(F_n\) leaves ordinary univariate polynomial sign tests. This removes an exponential enumeration of corners. It also gives the exact admissible scale for an arbitrary box by testing a common multiplier on its caps. Necessity here uses convexity. Theorem 2 works for integer boxes because its single adverse endpoint is attained by integer counts.

\subsection{Counting primaries instead of all light states}\label{counting-primaries-instead-of-all-light-states}

There is a different exact answer if the low coefficients must include the descendants of each added state. Let

\[ D(z)=\prod_{m\ge1}(1-z^m)^{-1},\qquad
 a_r=[z^r]D(z)\left(1-z+\sum_{i=1}^k b_i z^i\right)
 \quad (0\le r\le k).\]

This is the vacuum and positive-weight Virasoro character prescription without extra null states. The vacuum factor begins at oscillator two as in \href{https://arxiv.org/pdf/0712.0155\#page=16}{Maloney and Witten, (2.22)-(2.23)}. We impose this prescription only through level \(k\).

\textbf{Theorem 3.} For nonnegative integer primary multiplicities \(b_i<b^i\) the exact universal range for simple open-arc roots at every degree is \(b\le143\). For inclusive caps it is \(b<143\).

Indeed put \(p=143R\). For the strict cap at 143 the adverse infinite odd sum is

\[ \frac{p}{1-p^2}-\frac{R}{1-R^2}<1+R,
 \quad \frac{p}{1-p^2}>1+R .\]

The right side of the budget is now \(1+R\) because of the vacuum subtraction. Allowing the extra unit at level one alone already reverses the first inequality. A finite odd prefix of the inclusive caps therefore gives negative limiting normalized endpoint sign, by (1) and absolute convergence at \(-R\). Here \(D(-R)>0\). This proves necessity.

We give details for sufficiency to check the cost of dressing the spectrum. Put \(d_0=1\), \(d_1=(b_1-1)R\), \(d_i=b_iR^i\) for \(2\le i\le k\) and \(A(s)=\sum d_i s^i\). Then \(|d_i|\le t^i\), \(t=0.62\), and \(1-\sum_{i\ {\rm odd}}\max(d_i,0)>0.0026\), by \(p/(1-p^2)-2R<0.9974\). The normalized endpoint value is \(3D(-R)A(-1)+O(600t^k)\), with error at most \(600t^k\). For the other grid points in (3) replace \(A(s)\) by \(D(Rs)A(s)\) with the same error bound \(600t^k\). Indeed \(a_rR^r\le D(R/t)t^r<1.01t^r\) for the convolution through level \(k\). In extending each descendant series after the truncated primary sum, the tail for a primary at \(i\) costs at most \(t^i\sum_{m>k-i}(2e^{-\pi})^m\), since the partition number is at most \(2^m\) and both nomes have modulus at most \(e^{-\pi}\). Summing gives less than \(t^k\) per image.

For \(u\ge0.08\) the first term before dressing exceeds \(0.16-2R\), allowing for negative \(d_1\). Dressing costs at most \(2(D(R)-1)/(1-t)<0.025\), and the third image costs at most \(1.05(0.11)\) since \(D(e^{-\pi})<1.05\). For \(0<u<0.08\) divide by \(D(-R)\). In the first term replacing the resulting multiplier by one costs less than \(0.05u\). Indeed \(|Q+R|\le R(u+v)\) for \(Q=-R e^{-v-iu}\), \(v\le0.58u\), \(D(-R)>0.995\) and \(|D'|\le1.05\) on \(|z|\le0.005\). The third-image multiplier has modulus below \(1.02\). These elementary bounds follow from the product or the partition bound \([z^m]D\le2^{m-1}\) for \(m\ge1\). In the small-\(u\) estimate replace \(0.073\) by \(0.075\). For the even terms use \(2\cos(ru)-1.02\ge-r^2u^2\). A negative \(d_1\) can only help the bound relative to setting it to zero since \(2\cos u>1.02\). The remaining margin \((1.07-0.05-0.075\cdot2.2-9.2\cdot0.08)u\) beats the normalized error for \(k\ge51\).

For \(k\le50\) use the finite sign certificate also at \(l=k\), setting \(X_k=0\). Let \(p(m)\) be the partition number and retain the integer scale \(D\). Repeat the sign test with

\[\begin{aligned}
g[n]&=\sum_{i=0}^n f[n-i]p(i)D^i &&(0\le n\le k),\\
h[0]&=(-1)^l(g[k]-Dg[k-1]),\\
h[r]&=(-1)^l g[k-r](143^r-1)D^r &&(1\le r\le k).
\end{aligned}\]

All 1325 signs pass. The minimum ratio exceeds \(0.00267\). A concrete check isolates both jumps. For degree 58 take zero at positive even levels and, at odd levels, the greatest integer strictly below \(59497677412^{r/5}\). Increasing only \(a_5\) by one changes \((-R)^{58}P_{58}(0)\) from approximately \(4.06433\cdot10^{-12}\) to \(-5.19991\cdot10^{-13}\). For degree 14 take the primary counts \(143^r-1\) at odd levels and zero at even levels. Increasing only \(b_1\) by one changes the normalized endpoint value from about \(0.0112746\) to \(-0.00166986\). Both sign flips can be checked exactly before normalization by the recurrence above at zero. For the first example use the integer fifth root rounded down on \(59497677412^r-1\). Thus in these two explicit examples all zeros start inside and at least one ends outside.

This proves the stated range for the prescribed low spectrum. Consistency of the full operator algebra is outside this test.

\section{How much of the arc survives after the first escape?}\label{sec:3}

\textbf{Theorem 4 (exact worst fraction).} Allow triangular arrays of \textbf{signed real} coefficients with \(a_0=1\) and

\[ |a_r|\le \exp(2\pi\alpha r+o(k)),\quad 1\le r\le k,\]

where the error is uniform in \(r\). The smallest possible limiting lower fraction of roots lying exactly on the arc is

\[ f(\alpha)=
 \begin{cases}
 1 &\alpha\le\sqrt3/2,\\
 2\sqrt{1-\alpha^2} &\sqrt3/2<\alpha<1,\\
 0 &\alpha\ge1.
 \end{cases}\]

The lower bound counts distinct roots. The examples attain it even counting multiplicity and use nonnegative integers with the original strict exponential bound (for the first case take \(F_k\)). In fact on every compact interval \(I\) in \(0<x<1/2\) with \(y(x)>\alpha\) there are at least \(2k|I|-o(k)\) distinct arc roots. For \(\alpha\le h\) the normalized zero measure therefore converges to the image of \(2\,dx\) on the arc. Thus the range for full condensation exceeds the range for keeping every zero.

\subsection{A moving spectrum can hide only a small number of oscillations}\label{a-moving-spectrum-can-hide-only-a-small-number-of-oscillations}

Put \(Q(x)=\exp(2\pi i x-2\pi y(x))\) and \(B_k(z)=\sum_{r=0}^k a_r z^r\). Uniformly on \(I\), (1) gives

\[ e^{-2\pi ky}P_k(j(\tau))
 =2\Re(e^{-2\pi i kx}B_k(Q(x)))+O(e^{-\eta k})\]

for some \(\eta>0\). Indeed the relative weight at level \(r\) is exponentially small in \(r\) up to \(\exp(o(k))\), and the third image and error decay exponentially in \(k-r\).

Here is the needed control even if the coefficients have a growing subexponential prefactor. On any fixed disk of radius below \(e^{-2\pi\alpha}\) the supremum of \(|B_k|\) is at most \(\exp(o(k))\), and \(B_k(0)=1\). Choose two nested such disks containing \(Q(I)\) strictly inside the smaller one. Jensen\textquotesingle s formula in the larger disk bounds the number of zeros in the smaller by \(o(k)\). Its radius can be chosen to avoid all zeros for all \(k\). Divide out the Blaschke factors of these zeros for the smaller disk, with one factor per multiplicity. The remaining analytic function has no zero, has the same boundary modulus and has modulus at least one at zero. For its analytic logarithm the real part and the derivative are \(o(k)\) uniformly on a neighborhood of \(Q(I)\). Indeed subtract the real part from an \(o(k)\) upper bound and apply Harnack\textquotesingle s inequality and the interior gradient estimate for positive harmonic functions.

Each removed factor contributes \(O(1)\) to both the integral of the absolute log modulus on \(I\) and the total variation of its argument between zeros, with a uniform bound over zero locations. Its denominator stays away from zero. For a numerator \(Q(x)-a\) near the arc use the analytic inverse to write \((x-z)H(x)\) with \(Q(z)=a\) and \(H,1/H,H'\) bounded uniformly. Such bounds follow from injectivity and nonzero derivative of \(Q\) on the compact interval, by shrinking its complex neighborhood. The logarithmic singularity of \(x-z\) has bounded integral and the argument varies by at most \(\pi\) away from its zero. Points \(a\) far from the arc give the same estimates directly.

Thus on the intervals cut out by the \(o(k)\) actual zeros of \(B_k(Q(x))\) the summed argument variation is \(o(k)\). The bad set where \(|B_k(Q(x))|\le e^{-\eta k/2}\) has length \(o(1)\) by the log integral. On each remaining domain of definition of the argument consider

\[ g(x)=2\pi kx-\arg B_k(Q(x)).\]

The images of the bad parts, omitting the zeros themselves, have total length \(o(k)\) by integrating \(|g'|\). The sum of the positive endpoint advances of \(g\) is at least \(2\pi k|I|-o(k)\), taking one-sided limits. Use levels \(\pi(l+s)\), \(l\) integral. Averaging \(s\) over \([-1/3,1/3]\) gives a shift with only \(o(k)\) levels in the bad images, counted separately on each interval. In each positive advance choose consecutive levels between the endpoint values and take their first crossings in increasing order. Outside the bad images the signs alternate, since \(|\cos(\pi s)|\ge1/2\) and the error cannot reverse the sign. Losing a bad level costs at most two adjacent pairs. This gives the claimed count by the intermediate value theorem, with no monotonicity assumption on \(g\). Exhausting the allowed arc gives the lower bound.

\subsection{Sharpness by differentiation}\label{sharpness-by-differentiation}

Let \(W_k\) use the coefficients through degree \(k\) of a fixed real power series \(V\) analytic in the unit disk with \(V(0)=1\). Its coefficients grow at most subexponentially by Cauchy\textquotesingle s estimate. By the lower count at exponent zero \(W_k\) has \(2k|I|+o(k)\) distinct zeros on every compact interior subarc \(I\) (apply the lower bound also on the complement). By (1) its modulus is uniformly \(O(e^{2\pi ky})\) on the arc.

For \(\alpha>h\) add \(M_k L(X)\) with \(L\) a fixed nonzero real polynomial of degree \(d\) and \(\log M_k=2\pi\alpha k+o(k)\). On any finite union of disjoint compact intervals inside \(y<\alpha\) avoiding zeros of \(L\), of total \(x\) length \(s\), the added term dominates. There the common \((d+1)\)st derivative in \(X\) has at least \(2ks-o(k)\) distinct roots by Rolle\textquotesingle s theorem applied to \(W_k\). On each complementary interval, repeated Rolle with multiplicities bounds the number of roots of the perturbed polynomial by the remaining derivative roots there plus \(d+1\). The derivative degree is \(k-d-1\). Exhausting \(y<\alpha\) proves the upper fraction \(f(\alpha)\). For the statement in Theorem 4 use \(V=L=1\) and \(M_k=\lceil e^{2\pi\alpha k}\rceil-1\). Below or at \(h\) the degree already gives the upper bound.

\subsection{Does dressing change the macroscopic law?}\label{does-dressing-change-the-macroscopic-law}

For \(\alpha\ge0\) the law holds for primary caps as well. More generally convolve the nonconstant inputs with any fixed real series analytic in the unit disk with constant one, and add \(V\), through level \(k\). Convolution preserves the hypothesis by subexponential growth of the fixed coefficients. Taking only a level-\(k\) input gives \(L=1\) above. The primary case uses \(V=(1-q)/\Phi\) with \(\Phi=1/D\) and convolution by \(D\). No zero-free condition on \(V\) is needed. Reality matters. For \(V(z)=1+itz/(1-tz)\) with transcendental \(0<t<1\) and zero added input, the real part at real \(X\) is \(F_k\). At each of its roots the imaginary part is a monic polynomial in \(t\) with algebraic coefficients, hence nonzero.

\section{How accurately must a thermal experiment distinguish the extremal candidate?}\label{sec:4}

We use \hyperref[sec:primary]{the finite primary test} for positivity and integrality at every level.

Fix \(c=24k\) and let \(Z_k^0\) be Witten\textquotesingle s extremal candidate with no nonvacuum primaries through level \(k\). Allow only scalar modular spectra with one vacuum and nonnegative integer Virasoro primary multiplicities at \textbf{every} level. This includes \(Z_k^0\) by the finite primary test. We use the following consequence of that test. Any nonnegative integers \(b_1,\dots,b_{k-1}\) with \(b_k=0\) give a unique formal character with all primary counts nonnegative and integral. Indeed the last inequality of the test is \(b_k\le A\) with \(A\) a positive linear combination of the earlier counts including the vacuum. Operator products are not tested.

\begin{statementblock}{Theorem}{precision}{Precision at the self-dual point}

Let \(\delta\ge0\). Suppose at the single self-dual torus

\[ 0\le Z_k(i)/Z_k^0(i)-1\le\exp(-\delta k+o(k)).\]

The smallest limiting lower fraction on the arc is exactly \(f(1-\delta/(2\pi))\). The answer stays the same if we impose the bound uniformly at \textbf{every} \(\tau=iy\), \(y>0\), and also require no nonvacuum primary below level \(k-1\). Thus the sharp precision exponent forcing full limiting condensation is \(\pi(2-\sqrt3)\). At exponent zero the worst examples can have relative error \(O(e^{-\sqrt{k}})\) uniformly.

\end{statementblock}

More generally fix \(y_0\ge1\). At the single point \(iy_0\) the answer is \(f(y_0-\delta/(2\pi))\), unchanged under uniform control on \(y\ge y_0\) and \(0<y\le1/y_0\). The threshold becomes \(2\pi(y_0-h)\).

Indeed put \(p(i)=[z^i]D(z)\) and \(G_m=\sum_{i=0}^m p(i) F_{m-i}\). Then

\[ Z_k=Z_k^0+\sum_{r=1}^k b_r G_{k-r}.\]

For \(y\ge1\) the leading term of \(F_m(j(iy))\) is \(e^{2\pi my}\). The positive-power tail is nonnegative by the Hecke sum of \(j-744\) (summing translations keeps precisely the divisible indices). It is bounded by its value at \(y=1\), where (1) bounds the whole by \(C e^{2\pi m}\). Thus \(G_m\) and \(Z_m^0\) are between \(e^{2\pi my}\) and a fixed multiple of it by convergence of the partition series. Inversion handles \(y<1\). Hence \(b_r\le C e^{2\pi y_0 r-\delta k+o(k)}\le e^{(2\pi y_0-\delta)r+o(k)}\). For \(\delta\le2\pi y_0\) apply the dressed fraction law at \(y_0-\delta/(2\pi)\). For larger \(\delta\) use the conclusion at \(2\pi y_0\).

For \(\delta<2\pi(y_0-h)\) take \(k\ge2\) and choose just

\[ b_{k-1}=\left\lfloor\exp((2\pi y_0-\delta)k-\sqrt{k})\right\rfloor\]

among levels one to \(k\). Since \(b_k=0\) the finite primary test guarantees positivity throughout. Now \(G_1=X-743\), the relative error is uniformly at most \(C e^{2\pi y_0-\delta k-\sqrt{k}}\) on the indicated ranges, and sharpness follows by differentiating twice. At and above threshold use \(Z_k^0\).

The same construction with \(b_{k-1}\) just below \(e^{2\pi\alpha(k-1)}\) proves sharpness above \(h\) under strict primary caps with all levels checked. For Theorem 3 the finite odd prefix can likewise be placed strictly below level \(k\), so its failure examples pass the infinite test as well. Adding only a large constant at level \(k\) could violate (1) of the primary test paper.

\section{Which zero distributions can all real temperatures miss?}\label{sec:5}

Here is an inverse result at zero precision exponent. Set \(a=\pi\sqrt3\), \(b=2\pi\) and

\[ H(X)=2\pi\max_{\gamma\in\mathrm{SL}_2(\mathbb Z)}
          \operatorname{Im}(\gamma\tau),\quad X=j(\tau).\]

Equivalently \(H\) is minus the logarithm of the least modulus of a nome mapping to \(X\). It is continuous with range \([a,\infty)\) and harmonic off \([0,1728]\). Indeed off that slit there is a unique closest nome, using the standard fundamental domain and identifying its translated vertical edges. At an interior point of the slit two inverse branches tie, so \(H\) is the maximum of their two harmonic heights. In the coordinate \(\tau\) near the arc these are \(2\pi y\) and \(2\pi y/|\tau|^2\).

\begin{statementblock}{Theorem}{mixtures}{Limits determined by modular height}

Use the all-level class of the preceding theorem. Impose relative excess at most \(O(e^{-\sqrt k})\) uniformly on the imaginary axis. Among limits in local \(L^1\) of area of \(k^{-1}\log|Z_k(X)|\) that depend only on \(H(X)\), the possibilities are exactly

\[ U_\nu(X)=\int_{[a,b]}\max(H(X),s)\,d\nu(s)                   \tag{5}\]

for \textbf{every probability measure} \(\nu\) on this interval, including singular and purely atomic laws. The normalized root measures then converge weakly along the same subsequence to \(\Delta U_\nu/(2\pi)\) and different laws give different limits. This classification assumes dependence on modular height for the converse. We do not assume that every limiting potential has this symmetry.

\end{statementblock}

\textbf{Necessity.} The limit has a subharmonic representative. On \(H>b\), positivity of the state expansion bounds the modulus by the thermal value at the reduced height, giving \(U\le H\) by the preceding real-axis bounds. At a fixed thermal point with height greater than \(b\), equality follows from the submean inequality on disks and local \(L^1\) convergence, since the actual values converge on the logarithmic scale to \(H\). The maximum principle gives \(U=H\) on this connected region.

Write \(U=g(H)\) almost everywhere. Away from the slit use the local complex coordinate \(\tau\) where \(H=2\pi y\). Distributional subharmonicity gives \(g''\ge0\) on \((a,\infty)\), since every such height occurs off the slit. Take the continuous convex representative. It agrees with the subharmonic representative even across the open slit by disk averages. At each differentiability height in \((a,b)\) choose the corresponding interior arc point. On a circle of radius \(\epsilon\) in the \(\tau\) coordinate there, the mean of \(H-H_{\rm center}\) is \(C\epsilon+O(\epsilon^2)\) with \(C>0\), since the two linear parts have different gradients and their maximum has strictly positive mean. Thus \(g'<0\) would contradict the submean inequality. Consequently \(0\le g'\le1\) almost everywhere, and \(g(t)=t\) above \(b\). These conditions are equivalent to (5). Use \(g'_+\) as the cumulative distribution on \([a,b)\), including its right limit at \(a\), and place any remaining mass at \(b\).

\textbf{Sufficiency.} First take a finitely supported law. Its function \(g\) is a maximum of finitely many lines \(s t+d\) with \(0\le s\le1\), including \(t\) itself. Discard duplicates and inactive lines. For every other line \(s<1\) and \(0<d\le(1-s)b\). Take the extremal candidate and for each line add

\[ \lfloor e^{kd-2\sqrt k}\rfloor\,G_m,\qquad
 m=\max(1,\lfloor ks\rfloor).\]

For large \(k\) this prescribes positive light primaries only strictly below level \(k\), so it passes every primary test. The relative cost on the entire imaginary axis is \(O(e^{-2\sqrt k})\) for this fixed finite list by \(d\le(1-s)b\).

Off the slit the generating function for \(F_m\) is \(-zj'(z)/(j(z)-X)\) in the nome variable. Multiplying by \(D(z)\) or \((1-z)D(z)\) gives the series for \(G_m\) or \(Z_m^0\). The unique closest pole at \(z=z_X\) is simple. Its \(1/(1-z/z_X)\) coefficient is the respective multiplier there, which never vanishes. Subtract this term and use a slightly larger circle to obtain a locally uniform exponential remainder relative to \(z_X^{-m}\). Hence wherever one line strictly wins off the slit, the scaled log modulus tends to the maximum. The zero-slope case uses \(G_1=X-743\), nonzero off the slit. Ties are level curves of area zero. On compact sets the scaled logarithms are locally bounded above by Cauchy\textquotesingle s formula on a sufficiently small nome circle. Subharmonic compactness then gives local \(L^1\) convergence. Collapse to minus infinity is impossible on a unique-winner domain and every subsequential limit agrees almost everywhere there and on all such domains.

Approximate an arbitrary law by finite laws and diagonalize on growing disks, choosing the list so slowly that the relative error stays below \(e^{-\sqrt k}\) and the \(L^1\) errors vanish on each fixed disk. The potentials of the approximating laws converge locally uniformly by continuity of the kernel. The distributional Laplacian counts roots with multiplicity. The limiting measure has mass one because near infinity \(U=H=\log|X|+O(1/|X|)\) with harmonic error, by the cusp expansion. Local convergence therefore loses no mass. Equal root measures would make two potentials differ by an entire harmonic function zero near infinity, forcing equal laws.

For \(\nu\) concentrated at one value \(s\), the original arc charge is retained where \(H>s\) and displaced onto the contour \(H=s\) elsewhere, in the sense of (5). The normalized arc density before clipping is \(2\,dx\), by the jump of the normal derivative between the two displayed harmonic heights. Isolated endpoints carry no atom by continuity. In particular the two choices \(s=a,b\) give respectively all and zero limiting mass on the arc while the entire real-temperature curves agree to superpolynomial relative accuracy.

\subsection{Can the symmetry of the limit be inferred?}\label{can-the-symmetry-of-the-limit-be-inferred}

No. Fix any monic nonconstant polynomial \(B\) of degree \(r\) such that \(\Phi B(j)\) has nonnegative integer Laurent coefficients, for example \(B(X)=X\) since \(\Phi j=q^{-1}E_4^3/\Phi^{23}\). Fix \(0<\lambda<1/r\) small enough that \(\lambda\log B(1728)<b\). Put \(m=\lfloor\lambda k\rfloor\). Add to \(Z_k^0\) the polynomial

\[ \left\lfloor e^{bk-2\sqrt{k}} B(1728)^{-m}\right\rfloor B(X)^m .\]

It begins at a strictly positive weight. Its primary coefficients are nonnegative since \(\Phi B(j)^m=(\Phi B(j))^m/\Phi^{m-1}\) for \(m\ge1\). For \(y\ge1\), \(q^r B(j(iy))\) is at most its value at \(i\) by positivity. Thus the relative thermal error is at most \(e^{-2\sqrt k}\), also for \(y<1\) by inversion. The same dominant-term argument gives the potential

\[ \max\{H(X),\ b+\lambda\log(|B(X)|/B(1728))\}.\]

Off the slit and the finitely many zeros of \(B\), both functions are harmonic. They cannot coincide on an open set since this domain is connected and their logarithmic slopes at infinity differ. The excluded sets have area zero. For \(B(X)=X\) take an interior reduced horizontal segment at any fixed height strictly between \(h\) and one. The modulus of \(j\) varies there. Otherwise real analyticity would force it to be constant along the whole horizontal line, impossible since the first Fourier harmonic of \(|j|^2\) is positive by the nonnegative coefficients of \(j\). At two such points with different nonzero moduli choose \(\lambda\) small enough for the second term to win at both. This produces genuine angular dependence under the very same accuracy requirement.

\section{A sufficient primary test for the examples}\label{sec:primary}
Here is a short proof of the part of~\cite{primary} used above.
At $c=24k$, prescribe a single vacuum, arbitrary nonnegative
integral primary counts $b_1,\ldots,b_{k-1}$ and $b_k=0$.
Form the light state counts $a_i$ as in Section~\ref{sec:2}.
Write $\Phi=1/D$, $p(n)=[q^n]D$ and $C(n)=[q^n]j$.
It suffices to prove
\[
 H_m(l)=[q^l]\Phi F_m(j)>p(m)\qquad(m,l\ge1).
\]
Indeed $a_k\le\sum_{m=1}^k a_{k-m}p(m)$ by counting descendants
and using $b_i\le a_i$ with $b_0=1$. The primary count at $k+l$
is $\sum_{m=1}^k a_{k-m}H_m(l)+a_k[q^l]\Phi$, and the last
coefficient has absolute value at most one by Euler's pentagonal
theorem. Integrality follows from the series.

Put $N=ml$ and $T=[q^{N+1}]E_4^3D^{24}\Phi(q^m)$.
The Hecke sum in Section~\ref{sec:1} gives
$[q^i]F_m(j)=\sum_{d\mid(m,i)}(m/d)C(mi/d^2)$ for $i>0$.
The divisor one part after convolution and division by $m$
is $T$ with the constant and polar terms of $j$ omitted.
The total cost of these omissions and the separate pole of $F_m$
is at most $744+1+1$. Thus
\[
 H_m(l)/m\ge T-746-
 \sum_{\substack{d\mid m\\d\ge2}}\frac1d
 \sum_{1\le i\le l/d} C(mi/d).
\]
In $T$ the factor $\Phi(q^m)$ forbids multiples of $m$ in one
partition color. Ignore that color. Each summand $C(mi/d)$ counts
objects of size $s=mi/d+1\le N/4+1$ with an $E_4^3$ decoration
and 24 partition colors. Keep the decoration and merge colors
in pairs, sending parts of size $v$ to $2v$ or $2v-1$ according
to their color. This reversible encoding uses 12 colors and
size at most $2s$. For a nonempty sum, $N\ge4$ and the remaining
size $u$ is at least $N/2-1\ge N/4$. Filling with ones in the
other 11 colors gives $\binom{u+10}{10}\ge 4u\ge N$ choices.
So each summand is at most $T/N$. Their total weight is bounded
by $l\sum_{d\ge2}d^{-2}<2l/3\le N/3$ when $m\ge2$.

Finally $T\ge [q^2]E_4^3\,p(N-1)\ge 100000\,p(m-1)$ by using
just one unrestricted color. Since $p(m)\le 2p(m-1)$, the bound
$2T/3-746$ suffices. For the partition inequality, delete a one
if present. Otherwise reduce a smallest part by one, making it
the unique smallest part. Each operation is injective on its class.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents developed all
proofs, compared prior work and wrote the paper. Separate AI readers
checked the central arguments and replayed the sign tests. There has
been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{MSS13}

\bibitem[MSS13]{mss}
Adam Marcus, Daniel~A. Spielman, and Nikhil Srivastava.
\newblock {Interlacing Families I: Bipartite Ramanujan Graphs of All Degrees}.
\newblock arXiv:1304.4132, 2013.

\bibitem[MW10]{mw}
Alexander Maloney and Edward Witten.
\newblock {Quantum Gravity Partition Functions in Three Dimensions}.
\newblock {\em Journal of High Energy Physics}, 02:029, 2010.
\newblock \href {https://doi.org/10.1007/JHEP02(2010)029} {\path{doi:10.1007/JHEP02(2010)029}}.

\bibitem[SW18]{sw}
Naomi Sweeting and Katharine Woo.
\newblock {On the zeros of a class of modular functions}.
\newblock arXiv:1807.04310, 2018.

\bibitem[Tan27]{primary}
Karan Tandon.
\newblock A finite test for {Virasoro} primary multiplicities, 2027.
\newblock Companion preprint, submitted to Hexagon, 2701.01228.

\end{thebibliography}
\end{document}